\documentclass[11pt,letterpaper]{amsart}
\usepackage[margin=1.05in,top=1.02in,bottom=1.03in,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype,xcolor}
\definecolor{linkblue}{RGB}{14,59,108}
\usepackage[unicode,colorlinks=true,allcolors=linkblue,
  pdftitle={Undecidability of eventual periodicity for finite octal games},
  pdfauthor={Christopher D. Long}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Pos}{\mathbb N_{>0}}
\newcommand{\EP}{\mathsf{EP}}
\newcommand{\ce}{\Sigma^0_1}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\newcommand{\pow}{\mathcal P}
\newcommand{\val}{\mathcal C}
\newcommand{\eqs}{\mathcal E}
\newcommand{\gts}{\mathcal G}
\DeclareMathOperator{\adv}{adv}
\DeclareMathOperator{\mex}{mex}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Undecidability for finite octal games]{Undecidability of eventual periodicity\\ for finite octal games}
\author{Christopher D. Long}
\date{December 14, 2026}
\begin{document}
\begin{abstract}
Deciding whether the normal-play Sprague--Grundy sequence of a finite octal game is eventually periodic is $\Sigma^0_1$-complete. One can fix a finite octal code and vary only the position of a single additional digit $4$ beyond its end. Throughout the resulting family all Grundy values are at most $810$, and the single-heap losing positions are identical. Every positive instance eventually agrees with one fixed periodic sequence. In each negative instance the set of heap sizes with value $810$ fails to be recognizable in any integer base $k\ge 2$. We simulate a register machine by addition and intersection of sets of integers, use a single translation to select its input, and encode the system in the set equation realized by the octal construction of Eggimann and Grigoruk.
\end{abstract}
\maketitle

\section{Introduction}

Guy asked whether the nim-sequence of every finite octal game is ultimately periodic \cite[Problem~2]{Guy}. A positive instance admits a finite certificate by the Guy--Smith theorem \cite{GS}. Eggimann and Grigoruk \cite{EG} exhibited a bounded counterexample in which one can read off the powers of four on an arithmetic progression. Their construction raises a decision question. Given the finite rules, can an algorithm always tell whether a period will eventually appear?

The answer is negative even with almost the entire code fixed. Let $\N=\{0,1,\ldots\}$. Write $g(n)$ for the normal-play Grundy value of one heap of size $n$ and $\EP$ for the set of finite codes for which some $N,p\ge1$ satisfy $g(n+p)=g(n)$ for all $n\ge N$. For an integer $k\ge 2$, a set of nonnegative integers is $k$-recognizable if its canonical base-$k$ representations form a regular language. Completeness throughout is under computable many-one reductions, so $\ce$-complete means computably enumerable and hard for all computably enumerable sets.

\begin{theorem}\label{main}
The set $\EP$ is $\ce$-complete. There exist a fixed finite code $G_*$ with $d_0=0$ and positive integers $\alpha,\beta,B$, with $B>1$, having the following properties. For $x\ge1$ let $G_x$ be obtained from $G_*$ by placing a digit $4$ at
\[
                             k_x=\alpha+\beta x
\]
beyond its last nonzero digit, with intervening digits zero. Write $g_x$ for its Grundy sequence.
\begin{enumerate}
\item For every $x$, $0\le g_x(n)\le810$ for all $n$. The zero set is independent of $x$. For $n>15360$, $g_x(n)=0$ exactly when $512\mid n$.
\item The set $\{e\in\N:G_{B^e}\in\EP\}$ is $\ce$-complete.
\item There is a fixed $\beta$-periodic sequence $w$ such that, for each $x$, exactly one of the following holds. Either $g_x(n)=w(n)$ for all sufficiently large $n$, or $\{n:g_x(n)=810\}$ is not $k$-recognizable for any integer $k\ge2$.
\end{enumerate}
\end{theorem}

The constants are effective given a universal register machine. No computable function of the last nonzero position bounds the onset of the common tail, even when $\beta$ is supplied. The uniform theorem leaves individual codes such as $0.007$ and the general boundedness question unresolved.

\subsection{Background and proof strategy}
Waldmann related octal periodicity to regular languages of game positions \cite{W}. See also Duch\^ene, Marsault, Parreau and Rigo \cite[Conjecture~2 and Theorems~3 and~18]{DM}. In that setting a word can describe several heaps. Section~\ref{automatic} explains why a common set of \emph{single-heap} losing positions is compatible with undecidability. Earlier examples of undecidability for other impartial games include Larsson's simulations of cellular automata \cite{L} and the invariant vector games of Larsson and W\"astlund \cite{LW}. The latter allow a single move to change several coordinates. Here the only varying move acts on one heap and permits every split after the specified removal.

Addition of length sets represents concatenation over a unary alphabet. Je\.z \cite{J} used conjunction to generate the powers of four. Okhotin and Rondogiannis \cite{OR} combined the four sets in this construction into one unknown. Je\.z and Okhotin developed computation by unary grammars and systems of set equations \cite{JO10,JOC}, and encoded several variables by residues in one variable \cite{JO}. Two antecedents are especially relevant. In the authors' manuscript of \cite{JO}, Theorem~1 encodes a whole grammar, and the proof of Theorem~7 makes nonemptiness force cofiniteness. The usual combination of rules allows a union of separate intersections. The octal representation in \cite[Lemma~5.1]{EG} instead requires one intersection of two unions of shifted copies of the same sumset.

Three points are essential here. First, we keep the computation fixed and select an input by changing a single shift. Second, acceptance must force a periodic tail for \emph{all} auxiliary sets, since each of them will be visible in the game. Third, the left side of one rule must never combine with the right side of an unrelated rule. We address these points using a fixed input coordinate, two propagation rules and a separation argument with sums of five powers of six. We include the octal induction and its finite checks for a common spacing in Appendix~\ref{octal}.

\section{A finite test and a set equation}

A move in an octal game removes $k$ counters from one heap. The bits $1,2,4$ of the digit $d_k$ permit leaving, respectively, zero, one or two nonempty heaps. Leaving zero heaps means taking the whole heap. Leaving two permits every positive partition of the remainder, including equal parts. At $k=0$ the digit may be $0$ or $4$. The game is \emph{finite} if the code has finite support. We use normal play.

Let $T_0,U,S$ be the finite sets of removals permitting zero, one and two heaps, respectively. Write $\oplus$ for bitwise exclusive or and $\mex$ for the least missing nonnegative integer. By the Sprague--Grundy theorem \cite{Spr,Gru}, with the disjunctive sum evaluated by $\oplus$, we have $g(0)=0$ and, for $n>0$,
\begin{equation}\label{mex}
\begin{aligned}
g(n)=\mex\big(&\{0:n\in T_0\}\cup\{g(n-k): k\in U,\ k<n\}\\
             &{}\cup\{g(a)\oplus g(b):a,b\ge1,\ n-a-b\in S\}\big).
\end{aligned}
\end{equation}
Every child heap is smaller than its parent, even if $0\in S$.

\begin{proposition}[Guy--Smith test {\cite{GS,Sie}}]\label{window}
Let $K$ be the largest removal, or zero if there is none. For $N,p\ge1$ it suffices to check $g(n+p)=g(n)$ for
\[
                           N\le n<2N+K+p
\]
to obtain equality for every $n\ge N$. Consequently $\EP\in\ce$.
\end{proposition}
\begin{proof}
Use induction on $n$ starting at the upper endpoint. Any split at $n$ has a part at least $N$, which can be increased by $p$. In the reverse direction a split at $n+p$ has total at least $2N+2p$, so some part can be reduced by $p$ and still be at least $N$. Each comparison has smaller lower index than $n$. The removal size is unchanged. Unary moves also match by induction and neither heap can be taken whole. The two option sets agree. The criterion is the one in \cite[Theorem~2.4]{Sie}. Enumerating pairs $(N,p)$ and computing the required finite prefixes gives the assertion.
\end{proof}

Use $+$ for sumsets, so that $A+B=\{a+b:a\in A,\ b\in B\}$. For finite sets $E\subseteq\N$ and $I,J\subseteq\Pos$, consider the single equation with auxiliary notation
\begin{equation}\label{one}
   Z=\LL\cap\RR,\qquad \LL=E\cup(Z+Z+I),\quad \RR=E\cup(Z+Z+J).
\end{equation}
Outside $E$, both witnesses use strictly positive shifts. Hence there is a unique solution on $\N$, determined in order of increasing index.

\begin{lemma}[Eggimann--Grigoruk construction {\cite[Lemma~5.1]{EG}}]\label{game}
Put $P=153600$. From $E,I,J$ one can effectively construct a finite octal code with $d_0=0$ satisfying the bound and common zero-set assertion of Theorem~\ref{main} for all such triples. Its values satisfy
\begin{equation}\label{out}
             g(31244+Pj)=810\quad\Longleftrightarrow\quad j\in Z
                  \qquad(j\in\N).
\end{equation}
If $\LL,\RR,Z$ have a common eventual period $d$, then $Pd$ is an eventual period of $g$ and the eventual residue sets determine its tail. Each $s\in I$ contributes exactly one split removal $Ps-62277$. The rest of the code is independent of $I$.
\end{lemma}

The spacing $P=300\cdot512$ works even when the smallest shift is $1$. The six removal formulas and verification of this uniform choice are given in Appendix~\ref{octal}. A consequence of \eqref{out} is that every component encoded along a progression in $Z$ will obstruct periodicity if it fails to be eventually periodic.

\section{Counter computations with positive sets}\label{counter}

We use finite systems on subsets of $\Pos$ with the constants $\varnothing,\{1\}$ and the binary operations union, intersection and sum. All positive singletons can be built by addition. These operations are monotone and preserve unions of increasing chains of simultaneous approximations, since a membership witness uses finitely many inputs. Iteration from empty sets gives the least solution. In the systems below the solution is also unique by the dependency order described at the end of this section.

\subsection{Geometric progressions}
Fix $h\ge3$, put $B=4^h$, and let $\pow(c)=\{cB^j:j\ge0\}$ for $c\in\Pos$. We first realize these sets. Scale the four equations of Je\.z \cite{J} by $c$, starting with the system displayed in Example~1 of the authors' manuscript of \cite{JO}. This gives
\begin{align*}
Y_1&=\{c\}\cup ((Y_2+Y_2)\cap(Y_1+Y_3)),\\
Y_2&=\{2c\}\cup ((Y_1+Y_1)\cap(Y_2+Y_6)),\\
Y_3&=\{3c\}\cup ((Y_1+Y_2)\cap(Y_6+Y_6)),\\
Y_6&=(Y_1+Y_2)\cap(Y_3+Y_3).
\end{align*}
The solution is $Y_t=\{ct4^j:j\ge0\}$. Substitute these sets and divide by $c$. In each of the first two rows unequal exponents in the first sum give binary weight two and in the second sum give weight three. Equal exponents give weight one, and the common values are $4\cdot4^j$ and $8\cdot4^j$, respectively. In the last two rows the first sum has one bit in an even position and one in an odd position. In the second sum unequal exponents give four bits and equal exponents give two adjacent bits. Thus the respective common values are $12\cdot4^j$ and $6\cdot4^j$. This proves the identities, and positivity of the operands gives uniqueness.

Intersect $Y_1$ with the progression generated by $A=\{c\}\cup(A+\{c(B-1)\})$. The result is $\pow(c)$. Indeed, reduction of $j$ modulo $h$ shows that $4^j\equiv 1\bmod(4^h-1)$ holds exactly for $h\mid j$.

\subsection{Moving a digit}
A track $\ell\in\{0,\ldots,h-1\}$ holds a nonnegative integer $u_\ell$ by putting a single $1$ at base-four position $hu_\ell+\ell$, with the units position numbered zero. For a nonempty track set $F$ the valid codes are
\[
        \val_F=\sum_{\ell\in F}\pow(4^\ell)
          =\left\{\sum_{\ell\in F}4^\ell B^{u_\ell}: u_\ell\in\N\right\}.
\]
All the digits lie in distinct positions. For $X\subseteq\val_F$ and $\ell\in F$ define
\begin{equation}\label{advance}
         \adv_\ell(X)=\big(X+\pow((B-1)4^\ell)\big)\cap\val_F,
\end{equation}
suppressing $F$ in the notation.

\begin{lemma}\label{move}
Equation \eqref{advance} gives precisely the result of increasing $u_\ell$ by one in each code of $X$, leaving all other coordinates unchanged.
\end{lemma}
\begin{proof}
If $n\in X$ and $n'=n+(B-1)4^\ell B^j$ is valid, then
\[
                  n+4^\ell B^{j+1}=n'+4^\ell B^j.
\]
Each side has base-four digits at most two, so no carries occur. At position $hj+\ell$ the left side has digit at most one and the right side at least one. Thus $n$ has its marker there and $n'$ does not. Comparison at $h(j+1)+\ell$ and all other positions proves the claim. Conversely, an increment of that marker changes the code by the displayed summand with $j=u_\ell$.
\end{proof}

For distinct $a,b\in F$ the equality set $\eqs_{ab}$ for $u_a=u_b$ is obtained by replacing the two corresponding summands of $\val_F$ by $\pow(4^a+4^b)$. The strict comparison set $\gts_{ab}$ for $u_a>u_b$ satisfies
\[
                     \gts_{ab}=\adv_a(\eqs_{ab}\cup\gts_{ab}).
\]
By Lemma~\ref{move}, iteration gives all positive differences and only those. Equivalently, one can compute this comparison on the two tracks alone and then sum with the free remaining tracks.

\subsection{One fixed computation for all inputs}
Fix a deterministic register machine with $r\ge1$ nonnegative counters, initial contents $(e,0,\ldots,0)$, and a $\ce$-complete accepting set $K_0$. Its instructions increment and jump, or branch on zero and otherwise decrement and jump. We use a single accepting state. For clarity, let $e$ encode a program and its input by a computable pairing. Simulate the program and accept when it halts. This set is computably enumerable. Every computably enumerable set reduces to it by pairing a fixed semidecision program with the variable input. Undecidability follows by diagonalization, since a decider would allow a program that halts on its own index exactly when it does not halt there.

Here is why the simulator can be fixed once and for all, using the standard universal machine and counter constructions \cite{Tur} and \cite[Chap.~11]{M}. Two stacks and finite control suffice for a universal Turing machine. The stacks hold the tape on either side of the scanned symbol, and popping an empty stack supplies a blank. Store each as a base-$b$ integer with nonzero symbol digits, top digit least significant. Push multiplies by $b$ and adds a digit, and pop divides by $b$ retaining a remainder. A fixed number of scratch counters and finite control implement these operations by unit transfers. Decreasing the input counter to zero while pushing one symbol per step supplies the unary input. No minimal number of registers is required.

Set $h=2r+1$, use all tracks $F=\{0,\ldots,2r\}$, and freeze $u_0=e$. For $1\le i\le r$, register $i$ is $u_a-u_b$ with $a=2i-1$, $b=2i$. Let $R_q$ hold the codes reachable at state $q$. Its equation is the union of all incoming contributions, together at the initial state with
\[
        \pow(1+4)+\left\{\sum_{\ell=2}^{2r}4^\ell\right\}.
\]
This sets $u_0=u_1=e$ for every $e$, and every other coordinate to zero. The contributions out of $q$ to the respective successor equations are
\[
\begin{array}{ll}
\text{increment} & \adv_a(R_q),\\
\text{zero branch} & \adv_b(\adv_a(R_q\cap\eqs_{ab})),\\
\text{positive branch} & \adv_b(R_q\cap\gts_{ab}).
\end{array}
\]
The two increments on the zero branch preserve the register and strictly increase the code. Hence every complete transition increases the code. Inducting on code size and using Lemma~\ref{move}, we obtain exactly the configurations reached by finite runs. The initial term gives the starting configurations. Each incoming term has a predecessor of strictly smaller code with the same frozen coordinate. Equality and strict comparison partition the reachable inputs of a decrement instruction, since no register becomes negative. Put
\[
       V=R_{\rm accept},\qquad W=\val_{F\setminus\{0\}}.
\]
The frozen digit and the uniqueness of the remaining tracks give the key equivalence
\begin{equation}\label{trigger}
             V\cap(W+\{B^e\})\ne\varnothing\quad\Longleftrightarrow\quad e\in K_0 .
\end{equation}

\subsection{A sparse set}
In a separate subsystem use only $F'=\{0,1\}$ in every application of \eqref{advance}. The equation
\begin{equation}\label{clock}
     H=\{5\}\cup\adv_1(\adv_0(\adv_0(H)))
     \qquad\text{gives}\qquad H=\{B^{2j}+4B^j:j\ge0\}.
\end{equation}
This set has unbounded gaps. It will also rule out automaticity in every base.

\subsection{Dependency order}
Flatten the expressions into nodes for binary sums, unions, intersections, copies and constants. Ignoring edges from a sum to its operands leaves an acyclic graph. Indeed the recursions for powers, progressions, comparisons, machine transitions and \eqref{clock} all pass through a sum. Every sum in the computation uses two strictly positive operands, so membership is determined in order of length, then in topological order at the same length. Here length means the integer whose membership is being tested.

\section{Making acceptance force a common periodic tail}
We now construct a finite system of labelled sets $X_i$. Each ordinary label ranges over subsets of $\Pos$. Each label is assigned one of two colors, left or right. A rule for $i$ consists of a side and a pair $(a,b)$ of that color, together with an offset $t\ge0$. Its contribution is $X_a+X_b+\{t\}$. Let $L_i,R_i'$ be the unions on the two sides, with empty union allowed. Set
\begin{equation}\label{form}
                  X_i=E_i\cup(L_i\cap R_i').
\end{equation}
A seed $E_i$ is empty or $\{1\}$, except for two special constant labels $O_L,O_R$ with value $\{0\}$. The zero labels have no rules. We require that no rule use its own target as an operand. The two colors partition the labels. A target may have either color.

\subsection{Copies}
Use four copies of each computational node, indexed by color and a bit $p\in\{0,1\}$. An output of bit $p$ takes its left inputs from the left copies with bit $1-p$ and its right inputs from the right copies with bit $1-p$. The bit prevents self-use. On side $s$, a copy of $Y$ means the pair $(Y,O_s)$ using the specified copy of $Y$. All offsets are initially zero. Applying this table in the dependency order gives the original value in all four copies before the extra alternatives below are introduced.
\begin{center}
\begin{tabular}{lll}
\toprule
Node & Left alternatives & Right alternatives\\
\midrule
$Y+Z'$ & pair $(Y,Z')$ & pair $(Y,Z')$\\
$Y\cup Z'$ & copy $Y$ or copy $Z'$ & copy $Y$ or copy $Z'$\\
$Y\cap Z'$ & copy $Y$ & copy $Z'$\\
$Y$ & copy $Y$ & copy $Y$\\
constant & none, use seed & none, use seed\\
\bottomrule
\end{tabular}
\end{center}
Also provide unmodified singleton labels $1_L,1_R$ of value $\{1\}$ and unmodified copies of $A=\{1\}\cup(A+\{1\})=\Pos$ with the same bit convention. Here a copy of $A$ uses the other bit of $A$ on each side, together with the singleton on that side. These special labels are separate from all computational nodes.

\subsection{Detection and propagation}
Introduce a left label $T$ and a right label $U'$ with empty seeds. Fix one available bit for each indicated input. For the parameter $x\ge1$ set
\begin{align}
 T&=(W_L+1_L+\{x\})\cap(V_R+1_R),\label{t}\\
 U'&=(T+A_L)\cap(A_R+A_R).\label{u}
\end{align}
Labels in sums stand for their sets. In particular $W_L,V_R$ denote computational copies subject to the modifications below, while $W,V$ always refer to the original computation. The first term in \eqref{t} is the only rule with a variable offset. To \emph{every} computational copy, including auxiliary nodes and $H$, add the left alternative $T+A_L$ and the right alternative $U'+A_R$. Leave the special constants, $A$, $T$ and $U'$ unmodified.

The system still has a unique solution. All new pairs have strictly positive operands. The pairs using zero constants realize only acyclic same-length dependencies. Fix the two zero labels first, then evaluate all positive lengths in order using the preceding topological order for the copies at each length. The equations preserve the stated domains because each pair contains at least one ordinary operand. In particular, at length zero the only nonempty memberships are the two seeds at $O_L,O_R$.

\begin{lemma}\label{dichotomy}
Use $V,W$ from the original, unmodified computation. If $V\cap(W+\{x\})$ is empty, each computational copy retains its original value. Otherwise every computational copy and both $T,U'$ are cofinite in $\Pos$.
\end{lemma}
\begin{proof}
In the empty case, the original values with $T=U'=\varnothing$ solve the equations. Uniqueness precludes a spurious signal. In the other case all original memberships persist by induction in the dependency order, since every old alternative is retained and all operations are monotone. Equation \eqref{t} therefore contains some $n$. Since $T+A_L$ contains all integers greater than $n$ and $A_R+A_R$ contains all integers at least two, $U'$ contains every integer greater than $n$. Both new alternatives then hold at every length greater than $n+1$. This proves cofiniteness for all computational copies and hence for $T$ by \eqref{t}, since the two translated sets in that intersection are now cofinite.
\end{proof}

\section{Combining all labels with one intersection}\label{residues}

We adapt the residue method of Je\.z and Okhotin \cite{JO} and the separation argument in \cite[Lemma~4.1]{EG}. In particular, encoding different targets by distinct residues alone would not suffice. Each shift is applied to \emph{every} pair of summands, and one must exclude coincidences between the two sides even when their target labels are different.

\subsection{Residue assignment}
Number the $m$ labels from $0$ to $m-1$, starting with $O_L,O_R$, so that the ordinary input of every pair using a zero label precedes its target. Put
\[
 d=6^m,\qquad z_i=
 \begin{cases}
  6^i & i=0,1,\\
  6^i-d & i\ge2.
 \end{cases}
 \qquad Z_*=\bigcup_i\{dn+z_i:n\in X_i\}.
\]
Encode each seed by the same formula to form $E$. For each rule with target $i$, unordered operand pair $A=[a,b]$ and offset $t$, write $z_A=z_a+z_b$ and include the shift
\begin{equation}\label{shift}
              s=z_i-z_A+dt
\end{equation}
in $I$ on the left or $J$ on the right. Every shift is positive. For two ordinary inputs it is at least $d-2\cdot6^{m-1}+1$. A copy uses an earlier ordinary input and a zero label, so $6^i-6^a-6^b>0$ as well. All encoded lengths are nonnegative.

\subsection{Why unwanted sums disappear}
Let $C,D'$ be the actual label pairs of two sums from $Z_*+Z_*$. Suppose the first sum shifted by a left rule $(i,A,t)$ equals the second sum shifted by a right rule $(j,A',t')$. Here $C$ and $D'$ are arbitrary, with no color restrictions. Reduction modulo $d$ gives
\[
              z_C+z_i+z_{A'}\equiv z_{D'}+z_j+z_A\pmod d .
\]
After replacing each $z_i$ by $6^i$, each side is a sum of five powers of six with multiplicity. There are no carries and each sum is at most $5\cdot6^{m-1}<d$. Thus as multisets of labels
\begin{equation}\label{collision}
                  C+[i]+A'=D'+[j]+A .
\end{equation}
If $i\ne j$, the triples $[i]+A'$ and $[j]+A$ are disjoint. Indeed, $A,A'$ have opposite colors and neither rule uses its own target. The two entries of $D'$ cannot cover three entries. Thus $i=j$, and cancelling the targets leaves $C+A'=D'+A$. Since $A$ and $A'$ are disjoint, the two places in $C$ must cover $A$, including multiplicity. Hence $C=A$ and $D'=A'$.

For these pairs the actual integer on the left is
\[
 (dn_a+z_a)+(dn_b+z_b)+s=d(n_a+n_b+t)+z_i
 \qquad(n_a\in X_a,\ n_b\in X_b),
\]
and likewise on the right. Equality means the two rules witness the same length at the same target. Conversely every such pair of witnesses produces a common integer. Since $E$ occurs on both sides,
\[
 E\cup\big((Z_*+Z_*+I)\cap(Z_*+Z_*+J)\big)
 =\bigcup_i\{dn+z_i:n\in E_i\cup(L_i\cap R_i')\}=Z_*.
\]
Uniqueness of \eqref{one} gives $Z=Z_*$. The residues $z_i\bmod d$ are distinct, so we can recover each ordinary component by
\begin{equation}\label{read}
                n\in X_i\quad\Longleftrightarrow\quad dn+z_i\in Z\qquad(n\ge1).
\end{equation}

\section{The reduction and its consequences}\label{automatic}

\subsection{A sparse obstruction}
A finite-valued sequence is $k$-automatic if all its fibers are $k$-recognizable. This is equivalent to computing the sequence with a finite automaton with output on base-$k$ representations, by taking products of the machines for the fibers. Every eventually periodic sequence is automatic in every integer base $k\ge2$. One needs only a residue and a finite initial check.
\begin{lemma}\label{pump}
The set $H$ of \eqref{clock} is not $k$-recognizable for any integer $k\ge2$.
\end{lemma}
\begin{proof}
Suppose a finite automaton recognizes the representations. Pumping a loop on a sufficiently long accepted word gives canonical representations $uv^t w$ of integers $y_t\in H$ for every $t\ge1$, with $|v|>0$. Put $R=k^{|v|}$. Positional expansion gives
\[
                  y_{t+1}-R y_t=\text{constant}.
\]
Indeed, appending another copy of $v$ just before the fixed suffix $w$ multiplies the prefix value by $R$ and adds the value of $v$. The $y_t$ strictly increase and $y_{t+1}/y_t\to R$.

Write $y_t=B^{2j_t}+4B^{j_t}$. Since $j_t\to\infty$, the sequence $B^{2(j_{t+1}-j_t)}$ also tends to $R$. It is eventually constant, say $B^{2a}=R$ with $a\ge1$. But then
\[
              y_{t+1}-R y_t=4(B^a-B^{2a})B^{j_t},
\]
which is unbounded in magnitude.
\end{proof}

We will use standard closure properties of automatic sets \cite[Chap.~6]{Sh}. Recognizability is preserved under inverse images of fixed affine maps $n\mapsto an+b$ on the domain $n\ge1$, $an+b\ge0$, for integers $a>0$ and $b$. A finite automaton can check the relation $m=an+b$ by reading padded digits from the least significant end with a bounded carry, moving any negative constant to the other side. Intersect with the automaton for $m$, project away $m$, remove padding, and reverse the reading direction if necessary.

\subsection{The single additional digit}
\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{game}. Write $\sigma=z_T-z_{W_L}-z_{1_L}$, with subscripts denoting the labels used in \eqref{t}. The sole variable shift is $\sigma+dx$ in $I$. Thus the new digit is at
\[
       \alpha+\beta x,\qquad
       \alpha=P\sigma-62277,\qquad \beta=Pd.
\]
Using $6^i\le d/6$ in \eqref{shift} gives fixed shifts at most $7d/6$, encoded seeds at most $d/6$, and $\sigma\ge2d/3$. From the six rows in Appendix~\ref{octal}, every fixed removal is at most $P(7d/6)+25611$. The varying removal is at least $P(5d/3)-62277$, strictly larger since $d\ge 6^2$. Hence it is a new final digit $4$.

If the intersection in Lemma~\ref{dichotomy} is nonempty, every label is either cofinite or a fixed singleton. The list of cofinite labels is independent of $x$. Hence $Z$ eventually occupies exactly their residue classes modulo $d$. In $Z+Z$ any pair involving a cofinite label contributes a full tail in its sum class by fixing one member of the other label. Two singletons contribute one point. As the shifts have residues independent of $x$, both $\LL$ and $\RR$ have fixed eventual residue sets. Lemma~\ref{game} gives a common periodic word $w$ of period $\beta$ in the tail.

In the empty case, let $i$ be one copy of $H$. By \eqref{out} and \eqref{read},
\begin{equation}\label{affine}
       g_x(31244+Pz_i+\beta n)=810
        \quad\Longleftrightarrow\quad n\in H\qquad(n\ge1).
\end{equation}
All displayed heap sizes are positive. If the fiber of $810$ were recognizable in any base, affine closure would make $H$ recognizable in that base, contradicting Lemma~\ref{pump}. This excludes eventual periodicity, since a periodic tail gives recognizable fibers in every base.

Taking $x=B^e$ in \eqref{trigger} now gives $G_{B^e}\in\EP$ if and only if $e\in K_0$. This is a computable many-one reduction even if the output code is written densely, as every required index is computable. Proposition~\ref{window} supplies the upper bound on the set of all codes and also on its computable preimage under $e\mapsto G_{B^e}$.
\end{proof}

\subsection{Decision problems}
\begin{corollary}
For any fixed base $k\ge2$, deciding $k$-automaticity of the Grundy sequence is $\ce$-complete. The same holds for automaticity in some integer base.
\end{corollary}
\begin{proof}
The common periodic tail and the obstruction in every base give hardness by Theorem~\ref{main}. For the upper bound enumerate candidate finite automata with output, and also the base if needed. For each candidate $f$ check $f(0)=0$. For each of its finitely many outputs $v$, check universally at positive $n$ with $f(n)=v$ that every value below $v$ occurs as an option and $v$ does not. These are finite automaton tests using addition, order, the fibers of $f$, and finite disjunctions over pairs of outputs with specified XOR. Projection expresses existential quantification and complement handles universal quantification. These operations are effective \cite[Chap.~6]{Sh}. By uniqueness of \eqref{mex}, a candidate passes precisely when it computes $g$. For related verification of automata for game outcomes, see Liang \cite{Li}.
\end{proof}

\begin{corollary}
Given a finite octal code, regularity of the language of losing positions is $\ce$-complete, whether all finite positions or only two-heap positions are allowed. Here a position is a list of positive heaps, each encoded in unary and separated from the next by a delimiter.
\end{corollary}
\begin{proof}
We recall the regularity criterion of Waldmann \cite[Theorems~5 and~6]{W}, also discussed in \cite{DM}. If $g$ is eventually periodic, a finite automaton can determine each heap value as it scans the corresponding block and accumulate the XOR in finitely many bits. It accepts just when this XOR vanishes. Restriction to two heaps preserves regularity.

Conversely, in a finite automaton for the two-heap language, the state reached after $a^m\#$ determines the set of positive $n$ with $g(n)=g(m)$. Indeed precisely these suffixes $a^n$ yield XOR zero. Thus there are finitely many nonempty fibers on positive integers and each is unary regular. Iterating a single letter in a finite automaton is eventually periodic. Taking a common period of the fibers gives eventual periodicity of $g$. Now apply Theorem~\ref{main}.
\end{proof}

\para{A fixed second heap}
The single-heap win/loss sequence is the same throughout the family. With one more heap fixed in advance, the win/loss sequence already has undecidable periodicity. Indeed, take $i$ as in \eqref{affine} and $m_0=31244+Pz_i+5\beta$. The membership $5\in H$ persists under all extra alternatives, so $g_x(m_0)=810$ for every $x$. The position with heaps $m_0,n$ is losing exactly when $g_x(n)=810$, by XOR cancellation. This set is eventually periodic in the accepting case and has the sparse set \eqref{clock} on the progression \eqref{affine} otherwise.

\para{No computable bound on the onset}
Even knowing $\beta$ in advance, there is no computable bound in the last digit position on the onset of period $\beta$ for the positive instances in this family. Such a bound would turn the finite-window test into a decision procedure by applying Proposition~\ref{window} with that bound (increased to at least one) and $p=\beta$. The same reduction applies to eventual agreement with the particular fixed word $w$.

\appendix
\section{The octal realization at uniform spacing}\label{octal}
We give the details of Lemma~\ref{game} so its use for unrestricted finite shift sets can be checked independently. This appendix adapts the game and proof of Charlie Eggimann and Leon Grigoruk \cite[Lemma~5.1 and Appendix~B]{EG}, licensed \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}, with a fixed spacing $P=300Q$ and a separate forward verification of the prefix. Set
\[
       Q=512,\qquad b=30Q=15360,\qquad \rho(n)=n\bmod Q.
\]
The default value is $\rho(n)$. Values below $Q$ are called low. A high value $Q+h$ has tag $h$ with $0\le h<Q$. For each variable type $v$ the heap sizes are $a_v+Pj$, $j\ge0$. The following table specifies when the value is high. The distinct base sizes in this table have distinct residues modulo $Q$. Types $N,X$ refer to the same progression.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Type $v$ & $F$ & $N$ & $X$ & $C$ & $D$\\
\midrule
$a_v$ &30766 &31244 &31244 &61799 &92458\\
$h_v$ &192 &192 &298 &260 &264\\
Indices with value $Q+h_v$ & $\LL$ & $\RR\setminus\LL$ & $Z$ & $Z$ & $Z$\\
\bottomrule
\end{tabular}
\end{center}
There are also eleven fixed types called anchors, used only at $a_v$. The first is $A_0$ and the last five are named $H_h$ by tag.
\begin{center}\small
\begin{tabular}{lrrrrrrrrrrr}
\toprule
$a_v$ &1025&1536&1537&2048&2049&2560&4608&6656&8704&10752&12800\\
$h_v$ &0&0&1&1&2&6&12&18&27&46&77\\
\bottomrule
\end{tabular}
\end{center}
At $Q,Q+1$ the desired values are $1,0$, respectively. All sizes outside the stated exceptions have their default values.
\subsection{The removals}
The moves taking a heap or leaving one heap are
\begin{align*}
T_0&=\{1,\ldots,512\}\cup\{4608,6656,8704,10752,12800\},\\
U&=\{1,\ldots,2047\}\setminus\{511,512,1024,1536\}.
\end{align*}
Each row of the next table adds split removals $k=a_u-a_v-a_w+Ps$ for all indicated $s$. The last columns give a lower bound and the common residue modulo $Q$. The last two rows copy the index of their variable input.
\begin{center}
\begin{tabular}{ccccrr}
\toprule
$v$ & $w$ & $u$ & shifts & minimum possible $k$ & $\rho(k)$\\
\midrule
$H_{46}$ & $A_0$ & $F$ & $E$ &18989&45\\
$H_{12}$ & $A_0$ & $X$ & $E$ &25611&11\\
$X$ & $C$ & $F$ & $I$ &91323&187\\
$C$ & $D$ & $X$ & $J$ &30587&379\\
$X$ & $H_{77}$ & $C$ & $\{0\}$ &17755&347\\
$C$ & $H_{46}$ & $D$ & $\{0\}$ &19907&451\\
\bottomrule
\end{tabular}
\end{center}
In particular all these removals exceed $b$. The remaining split removals are chosen to supply smaller tags without creating unintended exceptions. Their definition uses only the type tables above.

\subsection{The finite checks}\label{checks}
Call a split a hit if its XOR equals the parent's default value. For residue $s$ form the set of unordered pairs, allowing repetition, of any types
\[
        \mathcal H_s=\{vw:\rho(a_v+a_w+s)=h_v\oplus h_w\}.
\]
This tests hits from two high parts. Define a conflict at $(v,w)$ for residue $s$ by
\[
 h_v\oplus h_w\in\Lambda(\rho(a_v-a_w-s)),\qquad
 \Lambda(r)=
 \begin{cases}
       \{0,1\}&r\in\{0,1\},\\
       \{r\}&\text{otherwise}.
 \end{cases}
\]
It is a necessary condition for a split at type $v$ to give the forbidden value $Q+h_v$ using a high part of type $w$ and one low part. Indeed, the low part has the residue in the formula and the only low exceptions are the two interchanged values. Call $s$ safe if there is no conflict with $v$ variable and $w$ any type.

For each odd $3\le s\le509$ which is safe with $\mathcal H_s=\varnothing$, take the least $k>Q$ congruent to $s$ such that $k\ge a_v-a_w$ for every conflicting pair of anchors. These removals form the auxiliary set $S_0$. The full set $S$ consists of $S_0$ and the six rows above.

\para{Finite certificate}
The accompanying \texttt{anc/verify\_octal.py} uses only integer arithmetic and verifies these statements.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item $|S_0|=185$ and $S_0\subseteq[1,b]$. Each of the six displayed residues is safe, with $\mathcal H_s$ consisting exactly of its displayed input pair.
\item Up to $b$, the actual Grundy sequence differs from $\rho$ exactly at the eleven anchors and the two interchanged positions, with the specified values.
\item Put $R_*=\{\rho(a_w): w\text{ any type}\}$. For each variable $v$, enumerate
\[
 W_v=\{h_w\oplus r:w\text{ an anchor},\ k\in S_0,\
       r=\rho(a_v-a_w-k)\notin R_*\}.
\]
The complement of $W_v$ in $[0,h_v]$ consists of $h_v$ alone, except for $X$, where it is $\{192,298\}$.
\end{enumerate}
The prefix test computes actual mexes forward. After computing $g(m)$ it forms all $g(i)\oplus g(m-i)$ for $1\le i\le\lfloor m/2\rfloor$ and adds these options to each future position $m+k\le b$, $k\in S_0$. No other splits are possible there.

For the last test, $a_v-a_w-k>0$ for all enumerated pairs. Outside $R_*$ the remaining part always has its default value under the inductive description, including when $Pj$ is added. Hence every tag in $W_v$ has an actual witness at every index.

\subsection{Proof of the octal induction}
The prefix check starts the induction. Take $n>b$, $r=\rho(n)$ and assume the description for smaller heaps. For each low value $c\ne r$ put $\delta=\rho(n-c)$. The removals $Q+\delta$ and $2Q+\delta$ belong to $U$. Both targets exceed $25Q$, have residue $c$ and differ by $Q$. At most one can be high since the four distinct variable progressions have different residues and step $P>Q$. Thus $c$ is attained. No unary move gives $r$ since its removal is nonzero modulo $Q$ and all its targets exceed $25Q$. Whole-heap removal is impossible.

\para{Detecting a hit}
Call a low part ordinary if it has its default value. Two ordinary parts have XOR of parity opposite to $r$, since every split removal is odd. The same applies if both parts are interchanged exceptions. With exactly one such exception and an ordinary part of value $c$, the XOR is $1\oplus c=c\pm1$ for the exceptional size $Q$, or $c$ for size $Q+1$. A hit would require a removal congruent to $1$ or $-1$ modulo $Q$, excluded by construction. One high and one low part give a high value.

Thus a hit needs two high parts. Their XOR is the XOR of the tags. By the first check, only the prescribed pairs can hit. For a prescribed pair of indices $i,j$, using index zero for any anchor, the parent is exactly $a_u+P(i+j+s)$. Conversely all such pairs are legal when the two input types occur. In the table the seed rows supply $E$ at $F$ and at the main progression $N,X$. The next two rows supply $Z+Z+I$ and $Z+Z+J$, respectively. The last rows copy $X$ to $C$ and $C$ to $D$. At the current heap every required witness uses smaller heaps because the removals are positive. In using $X$ as an input only the value $Q+298$ counts, so its earlier indices are exactly $Z$ by induction. Consequently the hit conditions in order of distinct base sizes are $\LL,\RR,Z,Z$. Elsewhere there is no hit and the mex is $r$.

\para{The least missing tag}
At a hit all low values are options. A high split option needs one high and one low part, so safety excludes the proposed tag. At the main progression safety excludes both tags $192$ and $298$. The third finite check supplies all lower tags apart from this possible gap at $192$.

A unary move supplying an excluded tag would have to reach the same tag. No anchor is in range and $P>\max U$. The only repeated variable tag is $192$ at $F,N$, with $31244-30766=478\in U$ and $P-478>\max U$. Thus just the move from the main heap to $F$ at the same index can fill this gap. It succeeds exactly on $\LL$. This proves the required values at $F,C,D$ and gives the following rule on the main progression, completing the induction.

\[
g(31244+Pj)=
  \begin{cases}
    12 & j\notin\RR,\\
    704 & j\in\RR\setminus\LL,\\
    810 & j\in Z.
  \end{cases}
\]
Translation by $Pd$ preserves the default value and adds $d$ to every progression index. This gives the claimed tail. Above $b$ the four exceptional residues $46,12,359,298$ are nonzero and all exceptions are high. The fixed prefix now gives the common zero set, proving Lemma~\ref{game}.\hfill$\square$

\clearpage
\section{Reproducibility and a small machine}\label{example}

The source archive contains two Python programs using only the standard library. Run the following commands at the archive root with Python 3.9 or later.
\begin{verbatim}
    python3 anc/verify_octal.py
    python3 anc/compile_game.py --test
    python3 anc/compile_game.py anc/example.json 1 --output game.txt
\end{verbatim}
The first checks the finite assertions of Section~\ref{checks}. The second exercises both branches of the example at the level of the labelled equations and compiles a game. The third writes the nonzero digits for $e=1$, one hexadecimal index and octal digit per line.

\subsection{Selecting the input}
The example in \texttt{anc/example.json} has one register. At state 0, if the register is zero the machine accepts. Otherwise it decrements, increments, and returns to state 0. It therefore accepts just $e=0$. Here $B=64$ and the first two members of $H$ are $5$ and $4352$.

At $e=0$ the zero branch takes the three tracked coordinates from $(0,0,0)$ to $(0,1,1)$. The accepting code is $1+4\cdot64+16\cdot64=1281$, so the first member of $T$ is $1282$. Every computational set contains all integers from $1284$ on. At $e=1$ the same accepting code remains in $V$ for the frozen input zero, but the shift $64$ selects a different input and $T$ stays empty. These calculations illustrate why the frozen digit is needed.

\subsection{Inspecting the output}
For this example the compiler produces $6955$ fixed nonzero digits plus the varying digit. At $e=0$ the last position has $2991$ binary digits. Sparse output avoids writing long runs of zeros. The compiler takes the machine as an argument. The proof fixes a universal machine by existence, with no reliance on a particular optimized instruction table.

For another way to check the output, remove the largest index $k_x$ and compare the remaining lines across inputs. They agree byte for byte. For all removals larger than $15360$, the residue modulo $512$ identifies the row of the split table. In particular, a removal $k$ in residue $187$ gives the corresponding member of $I$ as $(k+62277)/153600$. Its variable member is $\sigma+dx$. Consecutive machine inputs $e,e+1$ therefore change the final removal by $\beta(B-1)B^e$.

\subsection{A small test of the octal construction}
The numerical construction can also be tested without generating the large code of a register machine. Take $E=\{0\}$, $I=\{2\}$ and $J=\{1,2\}$. Then $\LL=Z=2\N$ and $\RR=\N$ by substitution and uniqueness. In addition to $S_0$ the split list is
\[
   17755,\quad 18989,\quad 19907,\quad 25611,\quad 30587,\quad
   184187,\quad 244923 .
\]
For example, the first three values on the main progression are $810,704,810$. A direct check through $92458+2P=399658$ agreed with the predicted sequence. To reproduce the check, assign all predicted values up to this bound. For each total $m$ form the set of XORs of the assigned values at $i,m-i$ for $1\le i\le\lfloor m/2\rfloor$. At $n$, take the union of these sets over totals $m=n-k\ge2$ with $k\in S$, include the whole-heap and unary options, and check \eqref{mex}. This checks every proposed value against all legal moves. It is separate from the forward calculation through $15360$ used in the proof.

The finite tests support the calculation in Appendix~\ref{octal} and illustrate the compiler. The proof of the simulation and the induction for arbitrary heap sizes are mathematical arguments.

\section*{Provenance}
Christopher D. Long selected the problem and directed the project. OpenAI Codex developed the reduction, drafted the manuscript, checked references, and wrote and ran the verification programs.

\end{document}